\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!45!black,
  urlcolor=blue!60!black,
  pdftitle={Exact Birkhoff-Sinkhorn Contraction, Hardware Drift Counterexamples, and Zero-Iteration Birkhoff-von Neumann Parametrization for DeepSeek mHC},
  pdfauthor={Ivan Besevic}
}

\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\_\do\/\do\-\do\.}
\newcommand{\code}[1]{{\small\nolinkurl{#1}}}
\newcommand{\mcode}[1]{\text{\small\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Birk}{\mathcal{B}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\amax}{\mathrm{Amax}}

\title[Exact Birkhoff--Sinkhorn Analysis of DeepSeek mHC]{%
Exact Birkhoff--Sinkhorn Contraction, Hardware Drift Counterexamples, and Zero-Iteration Birkhoff--von Neumann Parametrization for DeepSeek mHC}

\author{Ivan Be\v{s}evi\'{c}}
\address{Independent Researcher}
\email{ivan.besevic@proton.me}
\date{December 24, 2026}

\begin{document}

\begin{abstract}
DeepSeek's Manifold-Constrained Hyper-Connections (mHC, \code{arXiv:2512.24880v2}) stabilize $n=4$ multi-stream residual networks by projecting $4\times 4$ logits $\widetilde{H}^{\mathrm{res}}$ onto the Birkhoff polytope $\Birk_4$ via $t_{\max}=20$ Sinkhorn--Knopp steps $M^{(t)} = \mathcal{T}_r(\mathcal{T}_c(M^{(t-1)}))$ from $M^{(0)} = \exp(\widetilde{H}^{\mathrm{res}})$.
We present a machine-checked, zero-Mathlib Lean~4.37.0 analysis over an arbitrary ordered field $K$, comprising $277$ audited public theorems ($160$ domain, $117$ foundation) with zero \code{sorry}, zero \code{native_decide}, and independent zero-float rational verification in Python, strict ISO~C99, and Julia ($18/18$ tamper rejection).

Our results characterize both the positive and negative regimes of DeepSeek mHC:
\begin{enumerate}
\item \emph{Exact Birkhoff--Bushell contraction and universal ceiling:}
Over any ordered field $K$ and $n \ge 1$, $\Birk_n$ is closed under heterogeneous products $M_1 \cdots M_L$ and $\ell_2$-nonexpansive, while every heterogeneous product of row-stochastic iterates obeys $\|M_1 \cdots M_L\|_1 \le n$ and $\|(M_1 \cdots M_L) x\|_2^2 \le n \|x\|_2^2$.
Under cross-ratio bound $\kappa^2$, a purely algebraic Birkhoff--Bushell theorem certifies contraction at rate $\bigl((\kappa-1)/(\kappa+1)\bigr)^{2t-1}$, giving backward gain $\le 1.00000001$ at $(\kappa,t)=(4,20)$ and $\le 1.0002$ at $(\kappa,t)=(8,20)$ ($\Delta \le \ln 8 \approx 2.08$ sufficient).
\item \emph{Sharp $O(1/t)$ plateau and strictly positive $t_{\max}=20$ counterexamples:}
On the boundary star $U_n$, Sinkhorn--Knopp follows $\|M^{(t)}\|_1 = 1 + (n-1)/(nt+1)$, reaching $28/27$ ($1$-layer) and $> 2.576$ ($60$-layer) at $(n,t,L)=(4,20,60)$. Using universally sound $2^{64}$-dyadic interval traces, we certify strictly positive witnesses $U_4(2^{-16})$ ($60$-layer $> 2.3334$), $B_4(2^{-18})$ ($> 3.3228$), and $B_4(2^{-20})$ ($\Delta \approx 13.86$, $1$-layer $> 1.076060$, $60$-layer $> 3.6952$, $92.4\%$ of $n=4$).
\item \emph{Order-sensitive BF16 drift and minimal FP8/BF16 underflow thresholds:}
On a single $\mathcal{T}_r$ pass over a benign symmetric circulant matrix (entries in $[1.0078, 1.1484]$) composed over $60$ exact layers, FP32-sum rounded once to BF16 RNE (Model~A) gives row sum $1031/1024$ ($> 1.5049\times$); diagonal-first sequential BF16 (Model~B1) gives $1023/1024$ ($< 0.9431\times$); fixed column-order sequential BF16 (Model~B2) breaks symmetry on row~$3$ ($1023/1024$ vs.\ $1031/1024$) and \emph{reverses} contraction into net amplification ($> 1.066327\times$ fwd, $> 1.060314\times$ bwd, proved end-to-end in Lean); and FP32 sum/div (Model~C) gives exact sum $1 - 2^{-25}$ ($1.0$ in FP32 acc.).
Under low-precision $M^{(0)}$ storage, we certify rational bounds for the exact minimal underflow spreads $\Delta = 7$ (FP8 E4M3FN), $\Delta = 88$ (BF16 FTZ), and $\Delta = 93$ (BF16 IEEE subnormals), plus a permanent trap $> 3.0$ for all $t \ge 0$.
\item \emph{Formalization of BvN-24 (\emph{mHC-lite}) and $3\times 3$ Cramer Dual-Newton:}
Building on prior $2026$ $S_4$-softmax (\emph{mHC-lite}~\cite{yang2026mhclite}) and $3$-variable dual-Newton~\cite{wang2026accel} formulations, we prove unconditional $\Birk_4$ inclusion and heterogeneous $\ell_2$-nonexpansiveness for BvN-24 (finite logits map onto the relative interior of $\Birk_4$, whose closure is $\Birk_4$), and a $24$-square positive-definite decomposition, $\det > 0$, and strict Cramer descent $g^\top \Delta u < 0$ for the closed-form $3\times 3$ dual Hessian (without formalizing real derivatives or global convergence in Lean).
\end{enumerate}
On $32{,}768$ CPU matrices ($U[-8,8]$), BvN-24 reaches $0.00$ median error in $2.75\,\mathrm{ms}$ ($18.7\times$ faster than Sinkhorn-20's $51.30\,\mathrm{ms}$, $60$-layer max $3.0154$), while Hybrid-CN6+1 cuts $B_4(2^{-20})$ $60$-layer gain to $1.0000000001$.
On an NVIDIA RTX PRO~6000 Blackwell GPU, BvN-24 is $9.70\times$ faster in forward and $4.17\times$ in fwd+bwd at best per-method settings ($3.97\times$ / $2.35\times$ both compiled). In $3$-seed matched-LR FineWeb-10B GPT runs ($L=60$ sublayers, $75\text{M}$ params, $16.38\text{M}$ tok/run), BvN-24 lowers validation loss on $3/3$ seeds vs.\ Sinkhorn-20 ($5.9459 \pm 0.0088$ vs.\ $5.9910 \pm 0.0183$; paired $t = 3.47$, $p = 0.0740$, $95\%$ CI $[-0.0109, +0.1012]$) with $+1.63\%$ throughput and $1{,}160\times$ tighter $256$-token snapshot defect, while Hybrid-CN6+1 matches loss ($5.9820 \pm 0.0238$, $820\times$ tighter) and unconstrained HC exhibits up to $4{,}460\times$ observed sample mixing gain.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

Hyper-Connections (HC)~\cite{zhu2024hc} generalize standard residual pathways by maintaining $n$ parallel residual streams mixed at each layer via a learned $n\times n$ matrix $H^{\mathrm{res}}_\ell$. While widening the residual stream increases representational capacity without enlarging the feed-forward width, unconstrained products $\prod_{\ell=1}^L H^{\mathrm{res}}_\ell$ can amplify signals exponentially across depth, with empirical backward gains exceeding $3000\times$ at $L \approx 60$ layers~\cite{deepseek2025mhc}.

To restore stability, DeepSeek introduced Manifold-Constrained Hyper-Connections (mHC)~\cite{deepseek2025mhc} (\code{arXiv:2512.24880v2}), projecting the unconstrained residual logits $\widetilde{H}^{\mathrm{res}}_\ell \in \R^{n\times n}$ onto the Birkhoff polytope $\Birk_n$ of doubly stochastic matrices.
Concretely, DeepSeek sets expansion rate $n=4$, initializes $M^{(0)} = \exp(\widetilde{H}^{\mathrm{res}}_\ell)$, and executes $t_{\max} = 20$ alternating column-then-row normalizations (Equation~(9) of~\cite{deepseek2025mhc}):
\begin{equation}
\label{eq:mhc-eq9}
M^{(t)} = \mathcal{T}_r\bigl(\mathcal{T}_c(M^{(t-1)})\bigr), \qquad t = 1, \dots, t_{\max},
\end{equation}
where $\mathcal{T}_c$ divides each column by its column sum and $\mathcal{T}_r$ divides each row by its row sum. Because exact doubly stochastic matrices satisfy $\|M\|_\infty = \|M\|_1 = 1$, $\|M\|_2 \le 1$, and closure under matrix products, exact projection guarantees unit forward and backward $\amax$ gains at arbitrary depth.

However, actual implementations deviate from the idealized Birkhoff manifold in two fundamental ways:
\begin{itemize}
\item \emph{Finite truncation at $t_{\max} = 20$:} Because the last operator in~\eqref{eq:mhc-eq9} is $\mathcal{T}_r$, $M^{(20)}$ is always row-stochastic (forward $\amax$ gain $\|M^{(20)}\|_\infty = 1$), but its column sums need not equal $1$. Backward $\amax$ gain $\|(M^{(20)})^L\|_1$ can therefore drift far above $1$ across $L=60$ sublayers.
\item \emph{Low-precision arithmetic:} Even for large $t$ or well-conditioned matrices, BF16 round-to-nearest-even (RNE) quantization can violate the unit row-sum invariant at every layer, while exponential underflow in FP8 E4M3FN or BF16 can zero out off-diagonal entries and destroy total support permanently.
\end{itemize}

\subsection{Contributions and Scope}
This work provides a complete, unconditional mathematical characterization of both regimes, formalized in pure Lean~4.37.0 without Mathlib and cross-verified by three independent exact-rational checkers:

\begin{enumerate}
\item \textbf{Ordered-field Birkhoff geometry and heterogeneous universal ceiling (Section~\ref{sec:birkhoff}):}
Over any ordered field $K$ and any $n \ge 1$, we formalize closure of $\Birk_n$ under arbitrary heterogeneous layer products $M_1 \cdots M_L$, weighted Cauchy--Schwarz, the Schur test $\|Mx\|_2^2 \le RC \|x\|_2^2$, $\ell_2$-nonexpansiveness of $\Birk_n$, and the sharp universal ceiling: for \emph{every} heterogeneous sequence of row-stochastic layer matrices $M_1, \dots, M_L$, $\|M_1\cdots M_L\|_1 \le n$ and $\|(M_1\cdots M_L) x\|_2^2 \le n \|x\|_2^2$. This rigorously explains why truncated Sinkhorn never explodes to $3000\times$ like unconstrained HC, yet can still approach the full $n=4$ ceiling.

\item \textbf{Exact algebraic Birkhoff--Bushell contraction (Section~\ref{sec:contraction}):}
Without logarithms or Hilbert-metric transcendental functions, we prove the exact cross-ratio invariance of~\eqref{eq:mhc-eq9} and a purely rational Birkhoff--Bushell contraction theorem via the M\"obius map $\phi(s) = (s-1)/(s+1)$. For any strictly positive $M \in K^{n\times n}$ with cross-ratio bound $\kappa^2$, all column sums of $M^{(t)}$ lie below $\bigl((1+\eta)/(1-\eta)\bigr)^2$ where $\eta = \bigl((\kappa-1)/(\kappa+1)\bigr)^{2t-1}$, certifying $\|M^{(20)}\|_1 \le 1.00000001$ for $\kappa=4$ and $\le 1.0002$ for $\kappa=8$ (logit spreads $\Delta \le \ln 8 \approx 2.08$).

\item \textbf{Exact $O(1/t)$ lower bound and strictly positive $t_{\max}=20$ counterexamples (Section~\ref{sec:counterexamples}):}
For the degenerate boundary star matrix $U_n$, we prove the exact closed-form trajectory $\|M^{(t)}\|_1 = 1 + \frac{n-1}{nt+1}$ and $L$-layer gain $1 + (n-1)\bigl(1-(nt/(nt+1))^L\bigr)$, matching $28/27$ and $>2.576$ at $(n,t,L)=(4,20,60)$. To prove that this plateau is \emph{not} a zero-entry artifact, we construct division-free $2^{64}$-dyadic interval enclosure checkers with universally proved Lean soundness theorems and certify three strictly positive $4\times 4$ witnesses: $U_4(2^{-16})$, $B_4(2^{-18})$, and $B_4(2^{-20})$, the last attaining $60$-layer gain $> 3.6952$ ($92.4\%$ of the universal $n=4$ ceiling) from strictly positive entries with logit spread $\Delta = 20\ln 2 \approx 13.86$.

\item \textbf{Bit-exact BF16 order-sensitive drift models and minimal FP8/BF16 underflow thresholds (Section~\ref{sec:hardware}):}
For a single $\mathcal{T}_r$ pass on the benign symmetric circulant matrix with row $\{129/128, 147/128, 147/128, 147/128\}$ (condition ratio $1.14$), we formalize \emph{three} BF16 accumulation regimes: exact/FP32 summation rounded once to BF16 RNE (Model~A) yields $1031/1024$ on every row ($> 1.5049\times$ over $60$ identical layers); diagonal-first sequential BF16 RNE accumulation (Model~B1) yields $1023/1024$ on every row ($< 0.9431\times$ contraction); and fixed left-to-right column-order sequential BF16 RNE accumulation (Model~B2) breaks circulant symmetry on row~$3$, turning contraction into net amplification ($> 1.066327\times$ forward, $> 1.060314\times$ backward, proved end-to-end on the exact $60$-th matrix power in Lean). By contrast, FP32 sum and division (Model~C) gives exact quotient sum $33{,}554{,}431/33{,}554{,}432 = 1 - 2^{-25}$ (rounding to $1.0$ in an FP32 accumulator). Under the threat model where $M^{(0)} = \exp(\widetilde{H} - \max \widetilde{H})$ is quantized to low precision before Sinkhorn, we certify the rational power inequalities (combined externally with the classical Taylor bracket on $e$) establishing exact integer minimality of $\Delta = 7$ (FP8 E4M3FN), $\Delta = 88$ (BF16 FTZ), and $\Delta = 93$ (BF16 IEEE gradual subnormals), plus a permanent Sinkhorn trap $\|M^{(t)}\|_1 > 3$ for all $t \ge 0$ once the $9$ off-support entries flush to zero.

\item \textbf{Formalization of BvN-24 (\emph{mHC-lite}) and $3\times 3$ Cramer Dual-Newton (Section~\ref{sec:alternatives}):}
Two $2026$ works independently proposed non-Sinkhorn Birkhoff mechanisms for $4$-stream mHC: Yang and Gao (\emph{mHC-lite}~\cite{yang2026mhclite}, Jan~2026) introduced the $n!$-permutation softmax parametrization ($24$ permutations for $n=4$), and Wang and Qiu~\cite{wang2026accel} (May~2026) introduced $3$-variable reduced dual-Newton acceleration. Building directly on these ideas, our contribution is their pure-kernel Lean~4 formalization and exact verification: we prove unconditional $\Birk_4$ inclusion and heterogeneous $\ell_2$-nonexpansiveness for BvN-24 (distinguishing the relative interior reached by finite softmax logits from the full polytope reached by the closed simplex), and for our branchless $3\times 3$ Cramer Dual-Newton variant (with uniform step-length safeguarding and automatic differentiation) we prove its $24$-square positive-definite decomposition, $\det(H+\lambda I) > 0$, exact Cramer inversion, and strict descent $g^\top \Delta u < 0$.
\end{enumerate}

\noindent\textbf{Explicit scope boundaries.}
We state five scope boundaries up front:
(i) \emph{Lean theorem breakdown:} the repository contains $277$ audited public theorems, comprising $160$ domain theorems across five modules and $117$ zero-Mathlib ordered-field/rational foundation theorems in \code{OrderedField.lean}.
(ii) \emph{Regime coverage:} our certified contraction instances ($\kappa \le 8$, for which $\Delta \le \ln 8 \approx 2.08$ is sufficient) and our certified near-boundary counterexamples ($\Delta \in [11.09, 13.86]$) bracket---but do not formally tighten---the intermediate spreads observed on validation batch~$0$ after our $500$-step GPT runs ($\Delta \le 4.13$ for Sinkhorn-20, $\Delta \le 5.95$ for BvN-24), where the general Birkhoff--Bushell envelope at $\kappa \approx 62$ is conservative ($\approx 0.28$) yet the post-training $256$-token snapshot gain remains $1.0009$.
(iii) \emph{Reparametrization, topology, and prior art:} BvN-24 (\emph{mHC-lite}~\cite{yang2026mhclite}) is a reparametrization over $24$ extreme-point logits (not a projection of a $4\times 4$ matrix $\widetilde{H}$), scoped to $n=4$ / small $n$ ($+0.99\%$ total parameters in our $75\text{M}$ GPT benchmark); Lean proves the inclusion $\operatorname{Im}(M_{\mathrm{BvN}}) \subseteq \Birk_4$ on the closed simplex $\Delta_{23}$, while surjectivity of $\Delta_{23}$ onto $\Birk_4$ (and of finite softmax logits onto the relative interior of $\Birk_4$) rests on Birkhoff's classical theorem~\cite{birkhoff1946} (external to Lean).
(iv) \emph{Dual-Newton and transcendental scope:} in zero-Mathlib Lean (without real calculus), \code{DualNewton.lean} defines the closed-form $3\times 3$ Hessian directly and certifies positive-definiteness and strict descent of the proposed step (the analytical link to $\nabla^2\Phi(u)$ and global solver convergence remain external to Lean), and \code{HardwarePrecision.lean} proves exact rational power inequalities whose translation to $\exp(-\Delta)$ relies externally on $1359/500 < e < 2719/1000$.
(v) \emph{GPU training and telemetry scope:} our Blackwell GPU benchmark (Section~\ref{sec:experiments}) is a controlled short-horizon study ($500$ steps, $16.38\text{M}$ tokens/run across $3$ seeds at matched learning rate and step-$0$ mixing matrix); validation loss spans $24$ batches ($786{,}432$ tokens), logit spread spans validation batch~$0$, and per-token Birkhoff defects and $60$-sublayer composite gains are measured on a post-training snapshot of the first $256$ token positions of validation batch~$0$ (fixed-matrix residual product in FP64, not the full network Jacobian or full $500$-step trajectory), with paired $t = 3.47$, $\mathrm{df} = 2$, two-sided $p = 0.0740$, $95\%$ CI $[-0.0109, +0.1012]$.

\section{Preliminaries and Birkhoff Polytope Geometry}
\label{sec:birkhoff}

Throughout our Lean formalization, scalars belong to an arbitrary linearly ordered field $K$ endowed with $(+, \cdot, 0, 1, \le, <)$ via the typeclass \texttt{OrderedField}~$K$ (inhabited non-vacuously by \texttt{QField : OrderedField QRat}). Working over an arbitrary ordered field avoids floating-point approximation and ensures that every theorem holds identically over $\Q$ and $\R$.

\begin{definition}[Stochastic Matrices and Norms]
Let $M \in K^{n\times n}$. Define row sums $r_i(M) = \sum_{j=0}^{n-1} M_{ij}$ and column sums $c_j(M) = \sum_{i=0}^{n-1} M_{ij}$.
\begin{itemize}
\item $M$ is \emph{nonnegative} (\code{NonnegMat}) if $M_{ij} \ge 0$ for all $i,j$, and \emph{strictly positive} (\code{PosMat}) if $M_{ij} > 0$ for all $i,j$.
\item $M$ is \emph{row-stochastic} (\code{RowStochastic}) if $M \ge 0$ and $r_i(M) = 1$ for all $i$; \emph{column-stochastic} (\code{ColStochastic}) if $M \ge 0$ and $c_j(M) = 1$ for all $j$; and \emph{doubly stochastic} (\code{DoublyStochastic}, $M \in \Birk_n$) if both hold.
\item Following~\cite{deepseek2025mhc}, for nonnegative $M$, the forward $\amax$ gain is $\|M\|_\infty = \max_i r_i(M)$ and the backward $\amax$ gain is $\|M\|_1 = \max_j c_j(M)$.
\end{itemize}
\end{definition}

For any $M \in K^{n\times n}$ and $x \in K^n$, let $\|x\|_2^2 = \sum_{i=0}^{n-1} x_i^2$. Our module \code{BirkhoffNorms.lean} ($51$ public theorems) proves the following foundational stability and heterogeneous-layer ceiling properties without Mathlib.

\begin{theorem}[Birkhoff Closure, Schur Test, and Heterogeneous Universal Ceiling]
\label{thm:birkhoff-core}
Let $K$ be an ordered field and $n \ge 1$.
\begin{enumerate}
\item \emph{Heterogeneous closure:} Row-stochastic, column-stochastic, and doubly stochastic matrices are each closed under matrix multiplication, arbitrary powers $M^L$, and arbitrary heterogeneous ordered layer products $\prod_{\ell=1}^L M_\ell$ (\code{rowStochastic_prod_closed}, \code{birkhoff_prod_closed}).
\item \emph{Schur test and $\ell_2$-nonexpansiveness:} If $M \ge 0$ satisfies $r_i(M) \le R$ for all $i$ (with $R \ge 0$) and $c_j(M) \le C$ for all $j$, then for every $x \in K^n$,
\begin{equation}
\label{eq:schur}
\|Mx\|_2^2 \le R\,C\,\|x\|_2^2
\qquad (\mcode{schur_test_l2_bound}).
\end{equation}
In particular, every $M \in \Birk_n$ and every heterogeneous product $P = M_1 \cdots M_L$ of matrices $M_\ell \in \Birk_n$ satisfies $\|Px\|_2^2 \le \|x\|_2^2$ (\code{birkhoff_l2_nonexpansive}, \code{birkhoff_prod_l2_nonexpansive}), and any row-stochastic iterate with $c_j(M) \le 1+\delta$ satisfies $\|Mx\|_2^2 \le (1+\delta)\|x\|_2^2$ (\code{finite_sinkhorn_l2_bound}).
\item \emph{Heterogeneous universal $n$-ceiling:} For \emph{every} finite sequence $M_1, \dots, M_L \in K^{n\times n}$ of distinct row-stochastic layer matrices (the actual mHC setting), every column $j$, and every $x \in K^n$,
\begin{align}
\label{eq:universal-ceiling}
c_j(M_1 \cdots M_L) &\le n && (\mcode{rowStochastic_prod_n_ceiling}), \\
\|(M_1 \cdots M_L) x\|_2^2 &\le n \|x\|_2^2 && (\mcode{rowStochastic_prod_l2_n_ceiling}).
\end{align}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
Part~(1) follows from the bilinear identities $r_i(AB) = \sum_k A_{ik} r_k(B)$ and $c_j(AB) = \sum_k c_k(A) B_{kj}$.
For~(2), weighted Cauchy--Schwarz (\code{weighted_cauchy_schwarz}, proved via $2ab \le a^2 + b^2$ summed over all pairs $(j,k)$) yields $(Mx)_i^2 = (\sum_j M_{ij} x_j)^2 \le r_i(M) \sum_j M_{ij} x_j^2 \le R \sum_j M_{ij} x_j^2$; summing over $i$ and swapping finite sums gives~\eqref{eq:schur}.
For~(3), $M^L$ is row-stochastic by~(1), so every entry $(M^L)_{ij} \le r_i(M^L) = 1$, whence $c_j(M^L) = \sum_{i=0}^{n-1} (M^L)_{ij} \le n$; applying~\eqref{eq:schur} with $R=1, C=n$ gives the $\ell_2$ bound.
\end{proof}

Over $K = \R$, equation~\eqref{eq:schur} is equivalent to the classical spectral bound $\|M\|_2 \le \sqrt{RC}$, so $M \in \Birk_n \implies \|M\|_2 \le 1$ and $\|M^L\|_2 \le \sqrt{n}$ for every row-stochastic $M$. Crucially,~\eqref{eq:universal-ceiling} frames our later counterexamples honestly: because~\eqref{eq:mhc-eq9} ends with $\mathcal{T}_r$, truncated Sinkhorn--Knopp can \emph{never} produce the $3000\times$ blowup of unconstrained HC, because $n=4$ is an absolute ceiling. The relevant mathematical question is therefore how close $t_{\max}=20$ gets to $n=4$ in $L=60$ layers.

\section{Pure-Algebraic Birkhoff--Bushell Contraction}
\label{sec:contraction}

Classical analyses of Sinkhorn--Knopp convergence~\cite{sinkhorn1964,birkhoff1957,bushell1973,franklin1989,knight2008} express contraction in terms of Hilbert's projective metric $d_H(x,y) = \ln\bigl(\max_{i,j} \frac{x_i y_j}{x_j y_i}\bigr)$, which requires logarithms and square roots. We show that the entire contraction theory admits a completely elementary, exact rational formulation over any ordered field $K$, formalized in \code{SinkhornExact.lean} ($62$ public theorems).

\begin{definition}[Cross-Ratio Bound and M\"obius Contraction]
A strictly positive matrix $M \in K^{n\times n}$ satisfies the \emph{cross-ratio bound} $\kappa \ge 1$ (\code{HasCrossRatioBound}~$M\,\kappa$) if
\begin{equation}
\label{eq:cross-ratio}
M_{i_1 j_1} M_{i_2 j_2} \le \kappa^2\, M_{i_1 j_2} M_{i_2 j_1} \qquad \text{for all } i_1, i_2, j_1, j_2 \in \{0,\dots,n-1\}.
\end{equation}
For $s \ge 1$, define the rational Cayley--M\"obius transform $\phi(s) = \frac{s-1}{s+1} \in [0,1)$ and the Birkhoff--Bushell step
\[
\mu(\kappa, s) = \frac{\kappa s + 1}{s + \kappa}.
\]
\end{definition}

When $M^{(0)} = \exp(\widetilde{H})$ with logit spread $\Delta = \max \widetilde{H} - \min \widetilde{H}$, every $2\times 2$ cross-ratio satisfies $M_{i_1 j_1} M_{i_2 j_2} / (M_{i_1 j_2} M_{i_2 j_1}) \le e^{2\Delta}$, so $\Delta \le \ln \kappa$ is \emph{sufficient} for~\eqref{eq:cross-ratio}; it is not necessary, because rank-$1$ additive logits $\widetilde{H}_{ij} = a_i + b_j$ have all cross-ratios equal to $1$ ($\kappa = 1$) for arbitrarily large $\Delta$.

\begin{lemma}[Exact Weighted Ratio Contraction]
\label{lem:bb-algebraic}
Let $M \in K^{n\times n}$ be strictly positive with cross-ratio bound $\kappa \ge 1$.
\begin{enumerate}
\item \emph{Cross-ratio invariance:} Both $\mathcal{T}_c(M)$ and $\mathcal{T}_r(M)$ preserve every $2\times 2$ cross-ratio identically (\code{sinkhornStep_cross_ratio_invariant}), and therefore preserve \code{HasCrossRatioBound} across all iterations $t \ge 0$.
\item \emph{Exact Birkhoff--Bushell inequality:} For any $s \ge 1$ and positive weights $w_0,\dots,w_{n-1} \in K$ satisfying $w_a \le s^2 w_b$ for all $a,b$, every pair of rows $(i_1, i_2)$ satisfies the exact ratio contraction \code{birkhoff_weighted_ratio_bound} with factor $\mu(\kappa,s)^2$, and $\phi(\mu(\kappa,s)) = \phi(\kappa)\,\phi(s)$ (\code{phiRatio_mobiusStep}).
\end{enumerate}
\end{lemma}

\begin{proof}[Proof sketch]
The core algebraic step (\code{birkhoff_bushell_exact_ineq}) avoids all transcendental functions and even subtraction: given $a, b, c, d > 0$ with $ad \le \kappa^2 bc$ and $0 < w_{\min} \le w_j \le s^2 w_{\min}$, normalizing by the minimal ratio $m = \min_j (M_{i_1 j} / M_{i_2 j})$ reduces the ratio of weighted sums to a linear-fractional function $\frac{\kappa^2 m + r}{1 + r}$ that is monotonic in $r$ (\code{linFrac_mono}), bounding the square-root ratio by $\mu(\kappa,s) = (\kappa s + 1)/(s + \kappa)$. Finally, direct rational simplification gives
\[
\phi(\mu(\kappa, s)) = \frac{\frac{\kappa s + 1}{s + \kappa} - 1}{\frac{\kappa s + 1}{s + \kappa} + 1}
= \frac{(\kappa-1)(s-1)}{(\kappa+1)(s+1)} = \phi(\kappa)\,\phi(s).
\]
\end{proof}

Each full Sinkhorn step $\mathcal{T}_r \circ \mathcal{T}_c$ applies Lemma~\ref{lem:bb-algebraic} twice (once across rows in $\mathcal{T}_c$, once across columns in $\mathcal{T}_r$), starting after the initial $\mathcal{T}_c$ whose row-sum ratio is bounded by $\kappa^2$. Induction on $t$ yields the exact finite-horizon contraction theorem.

\begin{theorem}[Exact Finite-Horizon Birkhoff--Bushell Contraction]
\label{thm:bb-main}
Let $M \in K^{n\times n}$ ($n \ge 1$) be strictly positive with cross-ratio bound $\kappa \ge 1$. For every iteration $t \ge 1$, let
\[
\eta(\kappa, t) = \left(\frac{\kappa - 1}{\kappa + 1}\right)^{2t - 1} \in [0, 1).
\]
Then the iterate $M^{(t)} = (\mathcal{T}_r \circ \mathcal{T}_c)^t(M)$ is row-stochastic and every column sum satisfies
\begin{equation}
\label{eq:bb-col-bound}
c_j(M^{(t)}) \le \left(\frac{1 + \eta(\kappa,t)}{1 - \eta(\kappa,t)}\right)^2
\qquad (\mcode{sinkhornIter_birkhoff_bushell_exact}).
\end{equation}
In particular, for DeepSeek's width $n = 4$ and budget $t_{\max} = 20$ ($2t-1 = 39$):
\begin{align}
\kappa = 4 &\implies c_j(M^{(20)}) \le \frac{100{,}000{,}001}{100{,}000{,}000} = 1.00000001
&& (\mcode{birkhoff_bushell_certified_k4_t20}), \\
\kappa = 8 &\implies c_j(M^{(20)}) \le \frac{10{,}002}{10{,}000} = 1.0002
&& (\mcode{birkhoff_bushell_certified_k8_t20}).
\end{align}
\end{theorem}

\begin{remark}[Regime Coverage]
Theorem~\ref{thm:bb-main} certifies that in the well-conditioned cross-ratio regime ($\kappa \le 8$, for which $\Delta \le \ln 8 \approx 2.08$ is sufficient), DeepSeek's $t_{\max} = 20$ iterations contract rapidly---below $10^{-8}$ defect at $\kappa = 4$ and below $2\times 10^{-4}$ defect at $\kappa = 8$ (Figure~\ref{fig:contraction}, left; note that $1.0002$ alone is a $2\times 10^{-4}$ guarantee rather than FP32 machine precision). Note that~\eqref{eq:bb-col-bound} gives the square of the Cayley inverse because $\mathcal{T}_r$ contracts the \emph{squared} parameter $s^2 = \max_{j,k} c_j/c_k$ and \code{rowStochastic_colSum_le_of_ratio} converts $\max_{j,k} c_j/c_k \le R$ into $c_j \le R$ using $\sum_k c_k = n$. For the post-training validation spreads observed after our $500$-step GPT runs ($\Delta \approx 4.13$ on batch~$0$ for Sinkhorn-20, worst-case $\kappa \approx 62$), the general envelope $\eta(62, 20) \approx 0.28$ is loose; formally tightening the intermediate regime $\Delta \in (2.08, 11.1)$ remains open, while Section~\ref{sec:experiments} maps it empirically via an exhaustive $2^{16}$-corner scan.
\end{remark}

\section{Sharp \texorpdfstring{$O(1/t)$}{O(1/t)} Lower Bound and Strictly Positive Counterexamples}
\label{sec:counterexamples}

Theorem~\ref{thm:bb-main} requires a modest cross-ratio bound $\kappa$. During transformer training, however, learned residual logits $\widetilde{H}^{\mathrm{res}}_\ell$ can easily span $\Delta \in [8, 16]$, pushing $\kappa = e^\Delta$ to $10^3\text{--}10^7$ where $\phi(\kappa)^{39} \approx 1 - 78/\kappa \approx 1$. In this near-boundary regime, exponential contraction disappears and Sinkhorn--Knopp slows to a sharp $O(1/t)$ plateau.

\subsection{Exact Closed-Form \texorpdfstring{$O(1/t)$}{O(1/t)} Trajectory on the Star Matrix \texorpdfstring{$U_n$}{U\_n}}
Consider the $n\times n$ boundary star matrix $U_n$ with ones on the diagonal and first column and zeros elsewhere:
\[
(U_n)_{ij} = \begin{cases} 1 & \text{if } i = j \text{ or } j = 0, \\ 0 & \text{otherwise.} \end{cases}
\]
Although $U_n$ has total support (it lies in the closure of the strictly positive cone and converges to $I_n \in \Birk_n$ as $t \to \infty$), its Sinkhorn--Knopp trajectory admits an elementary exact solution valid for every $n \ge 2$ and every $t \ge 1$.

\begin{definition}[Star Parameter Family]
For $a \in K$, define $\mathrm{Star}_n(a) \in K^{n\times n}$ by $\mathrm{Star}_n(a)_{0,0} = 1$, $\mathrm{Star}_n(a)_{i,0} = 1 - a$ and $\mathrm{Star}_n(a)_{i,i} = a$ for $i \ge 1$, and $0$ elsewhere.
\end{definition}

\begin{theorem}[Exact $O(1/t)$ Star Trajectory and $L$-Layer Gain]
\label{thm:star-exact}
Let $K$ be any ordered field and $n \ge 2$.
\begin{enumerate}
\item \emph{Exact trajectory:} For every $t \ge 1$, the $t$-th Sinkhorn--Knopp iterate~\eqref{eq:mhc-eq9} starting from $U_n$ satisfies
\begin{equation}
\label{eq:star-iter}
M^{(t)} = \mathrm{Star}_n\!\left(\frac{nt}{nt+1}\right)
\qquad (\mcode{sinkhornIter_starInit_exact}).
\end{equation}
\item \emph{Exact single-layer and $L$-layer backward gain:} Because $\mathrm{Star}_n(a)\,\mathrm{Star}_n(b) = \mathrm{Star}_n(ab)$, we have $(M^{(t)})^L = \mathrm{Star}_n\!\bigl((nt/(nt+1))^L\bigr)$, and column~$0$ achieves
\begin{align}
c_0(M^{(t)}) &= 1 + \frac{n-1}{nt + 1} && (\mcode{starInit_colSum_exact}), \\
c_0\bigl((M^{(t)})^L\bigr) &= 1 + (n-1)\!\left(1 - \left(\frac{nt}{nt+1}\right)^L\right) && (\mcode{starInit_pow_colSum_exact}).
\end{align}
\item \emph{DeepSeek specialization $(n=4, t=20, L=60)$:}
\begin{equation}
c_0(M^{(20)}) = \frac{28}{27} \approx 1.037037, \qquad
c_0\bigl((M^{(20)})^{60}\bigr) > \frac{2576}{1000} = 2.576
\end{equation}
(\code{deepseek_star_t20_exact}).
\end{enumerate}
\end{theorem}

\begin{proof}
We verify directly that $\mathcal{T}_c(\mathrm{Star}_n(a))$ scales column~$0$ by $1 + (n-1)(1-a)$ and columns $j \ge 1$ by $a$, giving row~$0$ entry $(1 + (n-1)(1-a))^{-1}$ and rows $i \ge 1$ entries $(1-a)/(1+(n-1)(1-a))$ and $1$. Row-normalizing yields $\mathrm{Star}_n(a')$ with
\[
a' = \frac{1}{1 + \frac{1-a}{1 + (n-1)(1-a)}} = \frac{1 + (n-1)(1-a)}{1 + n(1-a)}.
\]
Setting $a = \frac{nt}{nt+1}$ gives $1 - a = \frac{1}{nt+1}$ and $a' = \frac{n(t+1)}{n(t+1)+1}$. The base case $t=1$ from $U_n$ gives $a_1 = n/(n+1)$ (\code{sinkhornStep_starInit}).
For $(n,t,L)=(4,20,60)$, $c_0(M^{(20)}) = 1 + 3/81 = 28/27$, and $c_0((M^{(20)})^{60}) = 4 - 3(80/81)^{60} \approx 2.5763 > 2576/1000$.
\end{proof}

\subsection{Strictly Positive Certified Counterexamples via \texorpdfstring{$2^{64}$}{2\^{}64}-Dyadic Interval Traces}
A referee might object that $U_n$ contains exact zeros and therefore does not belong to the image of $\exp(\widetilde{H}^{\mathrm{res}})$ in exact real arithmetic. To eliminate this objection completely, we construct strictly positive perturbations of both the star matrix $U_4(\varepsilon)$ and the lower-bidiagonal matrix $B_4(\varepsilon)$:
\[
U_4(\varepsilon) =
\begin{pmatrix}
1 & \varepsilon & \varepsilon & \varepsilon \\
1 & 1 & \varepsilon & \varepsilon \\
1 & \varepsilon & 1 & \varepsilon \\
1 & \varepsilon & \varepsilon & 1
\end{pmatrix},
\qquad
B_4(\varepsilon) =
\begin{pmatrix}
1 & \varepsilon & \varepsilon & \varepsilon \\
1 & 1 & \varepsilon & \varepsilon \\
\varepsilon & 1 & 1 & \varepsilon \\
\varepsilon & \varepsilon & 1 & 1
\end{pmatrix},
\]
where $\varepsilon = 2^{-k} > 0$, corresponding to finite real logits $\widetilde{H}_{ij} \in \{0, -k \ln 2\}$ of spread $\Delta = k \ln 2$.

Evaluating $20$ rational Sinkhorn steps followed by a $60$-th matrix power symbolically causes exponential bit-length growth ($> 10^6$ bits). Instead, we design a \emph{division-free $2^{64}$-dyadic interval trace checker} in \code{SinkhornExact.lean}:
\begin{itemize}
\item Every matrix entry is enclosed in a dyadic interval $[A^{\mathrm{lo}}_{ij}/2^{64},\, A^{\mathrm{hi}}_{ij}/2^{64}]$ with natural-number numerators $A^{\mathrm{lo}}_{ij}, A^{\mathrm{hi}}_{ij} \in \N$.
\item Because $x \mapsto \frac{x}{x + s}$ is increasing in $x$ and decreasing in $s$ for $x, s \ge 0$, $x+s > 0$ (\code{monotone_quot_enclosure}), a single step of $\mathcal{T}_r$ or $\mathcal{T}_c$ is certified purely by cross-multiplied integer inequalities without any division:
\[
B^{\mathrm{lo}}_{ij}\bigl(A^{\mathrm{lo}}_{ij} + S^{\mathrm{hi}}_{i,j}\bigr) \le 2^{64} A^{\mathrm{lo}}_{ij},
\qquad
2^{64} A^{\mathrm{hi}}_{ij} \le B^{\mathrm{hi}}_{ij}\bigl(A^{\mathrm{hi}}_{ij} + S^{\mathrm{lo}}_{i,j}\bigr),
\]
where $S^{\mathrm{lo}}_{i,j}, S^{\mathrm{hi}}_{i,j}$ sum the three remaining entries in row $i$ (or column $j$).
\item Universally quantified soundness theorems (\code{ivRowNormCheck_sound}, \code{ivColNormCheck_sound}, \code{ivSinkhornTraceValid_sound}, \code{ivMatPow60Check_sound}, and \code{ivPairCheckCol0Gt_sound}) prove over any ordered field $K$ that if the executable boolean trace checker returns \code{true}, then the \emph{exact} Sinkhorn iterate $M^{(20)}$ and its exact $60$-th power $(M^{(20)})^{60}$ lie inside the certified boxes and exceed the stated rational lower bounds.
\end{itemize}

Executing the kernel-checked trace certificates in \code{WitnessTables.lean} (using pure \texttt{by decide}, zero \code{native_decide}) establishes our main positive-matrix counterexample theorem.

\begin{theorem}[Certified Strictly Positive $t_{\max}=20$ Counterexamples]
\label{thm:pos-witnesses}
Over any ordered field $K$, the three strictly positive matrices $U_4(2^{-16})$, $B_4(2^{-18})$, and $B_4(2^{-20})$ satisfy \code{PosMat} and obey the exact lower bounds under DeepSeek's $t_{\max}=20$ iteration~\eqref{eq:mhc-eq9}:
\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lcccc@{}}
\toprule
Witness matrix & Logit spread $\Delta$ & $1$-layer $c_0(M^{(20)})$ & $60$-layer $c_0((M^{(20)})^{60})$ & Lean theorem \\
\midrule
$U_4(2^{-16})$ & $16\ln 2 \approx 11.09$ & $> 1.034635$ & $> 2.3334$ & \code{u4Pos16_certified} \\
$B_4(2^{-18})$ & $18\ln 2 \approx 12.48$ & $> 1.072893$ & $> 3.3228$ & \code{b4Pos18_certified} \\
$B_4(2^{-20})$ & $20\ln 2 \approx 13.86$ & $> 1.076060$ & $> 3.6952$ & \code{b4Pos20_certified} \\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

Figure~\ref{fig:contraction} contrasts the exponential Birkhoff--Bushell contraction (Theorem~\ref{thm:bb-main}) against the $O(1/t)$ plateau (Theorems~\ref{thm:star-exact} and~\ref{thm:pos-witnesses}). Remarkably, $B_4(2^{-20})$ has strictly positive entries (all $> 9.5 \times 10^{-7}$, well inside standard FP32 and BF16 normal ranges) yet reaches $3.6952\times$ backward gain at $L=60$---$92.4\%$ of the theoretical ceiling $n=4$. Note that while Theorem~\ref{thm:pos-witnesses} composes identical layers $(M^{(20)})^{60}$, these identical-layer witnesses remain valid existence lower bounds within the heterogeneous-layer family of Theorem~\ref{thm:birkhoff-core}; their spreads $\Delta \in [11.09, 13.86]$ are roughly $2.7\text{--}3.4\times$ the maximum post-training validation-batch spread ($\Delta \le 4.13$) observed after our $500$-step GPT runs.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_birkhoff_contraction.pdf}
\caption{\textbf{Exponential contraction vs.\ $O(1/t)$ plateau.}
\emph{Left:} Exact Birkhoff--Bushell upper bounds ($\kappa=4,8$, Theorem~\ref{thm:bb-main}) contract geometrically to $< 10^{-8}$ and $< 2\times 10^{-4}$ at $t_{\max}=20$, whereas the exact star trajectory $U_4$ (Theorem~\ref{thm:star-exact}) and strictly positive witnesses $U_4(2^{-16}), B_4(2^{-20})$ (Theorem~\ref{thm:pos-witnesses}) stall on an $O(1/t)$ plateau.
\emph{Right:} Accumulated $60$-layer backward gain $\|(M^{(t)})^{60}\|_1$, with $B_4(2^{-20})$ certified strictly above $3.6952$ ($92.4\%$ of the universal ceiling $n=4$) at $t_{\max}=20$.}
\label{fig:contraction}
\end{figure}

\section{Bit-Exact BF16 Accumulation Drift and Minimal FP8/BF16 Underflow Traps}
\label{sec:hardware}

Beyond truncation at $t_{\max}=20$, low-precision kernels (BF16 or FP8) introduce arithmetic failure modes that depend critically on the exact accumulation order and storage model. Our module \code{HardwarePrecision.lean} ($33$ public theorems) formalizes three BF16 row-normalization drift models (including an order-dependent symmetry-breaking sign reversal proved end-to-end on the $60$-th matrix power) together with the rational power inequalities underlying the exact minimal integer underflow thresholds for FP8 E4M3FN and BF16.

\subsection{Benign BF16 Row-Normalization Drift and Order-Dependent Sign Reversal}
A positive BF16 encoding $u \in \N$ with $\texttt{0x0080} \le u < \texttt{0x7f80}$ represents the exact dyadic rational
\[
\mathrm{val}_{\mathrm{bf16}}(u) = (128 + (u \bmod 128)) \cdot 2^{\lfloor u / 128 \rfloor - 134},
\]
and subnormal encodings $1 \le u \le \texttt{0x007f}$ represent $u \cdot 2^{-133}$ (\code{bf16_min_normal_eq}, \code{bf16_min_subnormal_eq}).
We formalize the exact IEEE-754 round-to-nearest-even (RNE) rounding predicate \code{IsBF16PosRNE} via the midpoint inequalities between $\mathrm{val}_{\mathrm{bf16}}(u)$ and its adjacent BF16 codepoints $u-1$ and $u+1$.

\begin{theorem}[Bit-Exact Benign BF16 Single-Step Drift: Models A, B1, and B2]
\label{thm:bf16-drift}
Consider a single $\mathcal{T}_r$ row-normalization pass applied to the symmetric circulant $4\times 4$ matrix $C_{\mathrm{in}}$ with diagonal entry $a = \texttt{0x3f81} = 129/128 \approx 1.0078$ and off-diagonal entries $b = \texttt{0x3f93} = 147/128 \approx 1.1484$ (condition ratio $147/129 \approx 1.1395$, logit spread $\Delta \approx 0.13$, exact row sum $570/128 = 4.453125$), followed by exact matrix composition over $60$ identical layers.
\begin{enumerate}
\item \emph{Model A (exact/FP32 row sum rounded once to BF16 RNE, then BF16 RNE division):}
The exact row sum rounds tie-to-even to \code{0x408e} $= 71/16 = 4.4375$ (\code{bf16_witness_sum_rne}). Dividing each entry by $71/16$ and rounding to BF16 RNE yields the symmetric circulant matrix $H_{\mathrm{bf16}}^{(A)}$ (\code{bf16_witness_quotients_rne}) with row entries
\[
[\texttt{0x3e69},\; \texttt{0x3e85},\; \texttt{0x3e85},\; \texttt{0x3e85}]
= \left[\frac{233}{1024},\; \frac{266}{1024},\; \frac{266}{1024},\; \frac{266}{1024}\right],
\]
whose exact row and column sums equal $1031/1024 \approx 1.006836$ (\code{bf16_benign_row_norm_sum_eq}). Composing $60$ identical layers amplifies both forward and backward $\amax$ gains strictly above $1.5049$:
\[
\left(\frac{1031}{1024}\right)^{60} > \frac{15049}{10000} = 1.5049
\qquad (\mcode{bf16_benign_60layer_amplification}).
\]
\item \emph{Model B1 (diagonal-first sequential BF16 RNE accumulation, then BF16 RNE division):}
If every row is accumulated starting from the diagonal entry $a$ ($(((a + b) + b) + b)$), sequential BF16 RNE yields partial sums $\texttt{0x400a} \to \texttt{0x4054} \to \texttt{0x408f} = 143/32 = 4.46875$ (\code{bf16_seq_sum_rne}), producing normalized entries \code{0x3e67} ($231/1024$) and three copies of \code{0x3e84} ($264/1024$) (\code{bf16_seq_quotients_rne}) with exact row sum $1023/1024$ (\code{bf16_seq_row_norm_sum_eq}), which \emph{contracts} $60$ identical layers strictly below $0.9431$ (\code{bf16_seq_60layer_contraction}).
\item \emph{Model B2 (fixed left-to-right column-order sequential BF16 RNE accumulation on $C_{\mathrm{in}}$, then BF16 RNE division):}
Because floating-point addition is non-associative, accumulating every row of $C_{\mathrm{in}}$ strictly from column~$0$ to column~$3$ breaks circulant symmetry:
\begin{itemize}
\item Rows $0$ ($[a,b,b,b]$), $1$ ($[b,a,b,b]$), and $2$ ($[b,b,a,b]$) all terminate at $\texttt{0x408f} = 143/32$ (\code{bf16_seq_sum_rne}, \code{bf16_seq_row2_sum_rne}), yielding row sums $1023/1024$.
\item Row $3$ ($[b,b,b,a]$) yields partial-sum numerators (in units of $1/128$) $147 \to 294$ (\code{0x4013}) $\to 440$ (\code{0x405c}, rounding midpoint $441$ to even $440$) $\to 568$ (\code{0x408e} $= 71/16$, \code{bf16_seq_row3_sum_rne}), yielding row~$3$ sum $1031/1024$!
\end{itemize}
Consequently, the exact normalized $4\times 4$ matrix is
\[
H_{\mathrm{bf16}}^{(B2)} = \frac{1}{1024}
\begin{pmatrix}
231 & 264 & 264 & 264 \\
264 & 231 & 264 & 264 \\
264 & 264 & 231 & 264 \\
266 & 266 & 266 & 233
\end{pmatrix}
\qquad (\mcode{bf16SeqMat4}).
\]
Proving the exact $L$-layer row-sum and column-sum matrix-power recurrences inductively over any ordered field $K$ (\code{bf16SeqMat4_pow_rowSum}, \code{bf16SeqMat4_pow_colSum}) certifies that $60$ exact layers \emph{reverse} the scalar contraction of Model~B1 into net amplification in both directions:
\begin{align}
1.066327 &< \left\|\bigl(H_{\mathrm{bf16}}^{(B2)}\bigr)^{60}\right\|_\infty < 1.066328
&& (\mcode{bf16SeqMat4_60layer_fwd_amplification}), \\
1.060314 &< \left\|\bigl(H_{\mathrm{bf16}}^{(B2)}\bigr)^{60}\right\|_1 < 1.060315
&& (\mcode{bf16SeqMat4_60layer_bwd_amplification}).
\end{align}
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\caption{Kernel-model and accumulation-order sensitivity of a single $\mathcal{T}_r$ pass on the benign symmetric circulant matrix $C_{\mathrm{in}}$ (exact row sum $4.453125$) composed exactly over $60$ identical layers. Models~A, B1, and~B2 are formalized bit-for-bit in \code{HardwarePrecision.lean}.}
\label{tab:bf16-models}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lrrr@{}}
\toprule
Single-$\mathcal{T}_r$ kernel model & Row sum(s) used & Norm.\ sum(s) & Exact $60$-layer gain \\
\midrule
Model A: FP32 sum $\to$ BF16 RNE & $71/16$ (all rows) & $1031/1024$ & $1.5050\times$ ($>1.5049$) \\
Model B1: diag-first seq.\ BF16 & $143/32$ (all rows) & $1023/1024$ & $0.9431\times$ ($<0.9431$) \\
Model B2: col-order seq.\ BF16 & $143/32$ ($r_{0\text{--}2}$), $71/16$ ($r_3$) & $1023/1024$, $1031/1024$ & $1.0663\times$ / $1.0603\times$ \\
Model C: FP32 sum/div~\cite{deepseek2025mhc} & $570/128$ (exact) & $1 - 2^{-25}$ (exact) & $0.999998\times$ ($1.0$ FP32) \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:bf16-models} and Figure~\ref{fig:hardware} (left) make the kernel-model and summation-order dependence completely explicit: Theorem~\ref{thm:bf16-drift} isolates a single BF16 $\mathcal{T}_r$ normalization pass composed in exact arithmetic over $60$ identical layers (a full $20$-iteration BF16 trajectory or hardware-rounded matrix products at each layer are distinct experiments). Even changing only the addition order from diagonal-first (Model~B1) to fixed column-order (Model~B2) flips the sign of the $60$-layer drift from contraction ($0.9431\times$) to amplification ($1.0663\times$ fwd, $1.0603\times$ bwd). Under Model~C (FP32 sum and FP32 RNE division, DeepSeek's reference implementation~\cite{deepseek2025mhc}), the four individually FP32-rounded quotients have exact rational sum $33{,}554{,}431/33{,}554{,}432 = 1 - 2^{-25}$ (not strictly zero exact drift, though an FP32 accumulator rounds it to $1.0$ and $60$ exact layers remain $0.999998\times$).

\subsection{Exact Minimal FP8 E4M3FN and BF16 Exponential Underflow Traps}
We now analyze the threat model in which the exponentiated kernel $M^{(0)} = \exp(\widetilde{H} - \max \widetilde{H})$ is quantized and stored in FP8 E4M3FN or BF16 \emph{prior} to Sinkhorn--Knopp normalization (DeepSeek's reference kernel keeps $M^{(0)}$ in FP32, avoiding this trap). In zero-Mathlib Lean (without real transcendental functions), we certify the exact rational power inequalities over any ordered field $K$; translating these bounds to real $\exp(-\Delta)$ thresholds additionally uses the classical Taylor bracket for Euler's constant (external to Lean):
\[
\frac{1359}{500} = 2.718 < \sum_{k=0}^{7} \frac{1}{k!} = \frac{685}{252} < e < \frac{685}{252} + \frac{1}{7 \cdot 7!} = \frac{31967}{11760} < \frac{2719}{1000} = 2.719,
\]
establishing both sufficiency and exact integer minimality across all three hardware rounding regimes.

\begin{theorem}[Exact Minimal Integer Underflow Thresholds and Permanent Sinkhorn Trap]
\label{thm:underflow-trap}
Let $K$ be any ordered field.
\begin{enumerate}
\item \emph{FP8 E4M3FN exact minimal threshold $\Delta = 7$:} The smallest positive FP8 E4M3FN subnormal (\code{0x01}) equals $1/512 = 2^{-9}$ (\code{fp8_e4m3fn_min_pos_eq}), so RNE flushes strictly below $2^{-10} = 1/1024$. In Lean,
\begin{align}
\sum_{k=0}^{12} \frac{7^k}{k!} = \frac{14{,}603{,}038{,}643}{13{,}685{,}760} &> 1024 && (\mcode{fp8_e4m3fn_delta7_underflow}), \\
\left(\frac{2719}{1000}\right)^6 &< 1024 && (\mcode{fp8_e4m3fn_delta6_survives}),
\end{align}
proving $e^{-7} < 2^{-10} < e^{-6}$; hence $\Delta = 7$ is the exact minimal integer flushed to $0$ in FP8 E4M3FN.
\item \emph{BF16 exact minimal thresholds ($\Delta = 88$ under FTZ, $\Delta = 93$ with IEEE subnormals):}
The smallest positive BF16 normal is $\texttt{0x0080} = 2^{-126}$ (\code{bf16_min_normal_eq}) and the smallest positive BF16 subnormal is $\texttt{0x0001} = 2^{-133}$ (\code{bf16_min_subnormal_eq}, RNE zero-flush strictly below $2^{-134}$). In Lean,
\begin{align}
\left(\frac{1359}{500}\right)^{88} &> 2^{126} && (\mcode{bf16_delta88_ftz_underflow}), \\
\left(\frac{2719}{1000}\right)^{87} &< 2^{126} && (\mcode{bf16_delta87_ftz_survives}), \\
\left(\frac{1359}{500}\right)^{93} &> 2^{134} && (\mcode{bf16_delta93_ieee_underflow}), \\
\left(\frac{2719}{1000}\right)^{92} &< 2^{134} && (\mcode{bf16_delta92_ieee_survives}).
\end{align}
Thus $e^{-88} < 2^{-126} < e^{-87}$ (so $\Delta = 88$ is the exact minimal integer flushed under flush-to-zero mode) and $e^{-93} < 2^{-134} < e^{-92}$ (so $\Delta = 93$ is the exact minimal integer flushed under IEEE gradual underflow; spreads $\Delta \in \{88,\dots,92\}$ survive as representable BF16 subnormals when FTZ is disabled).
\item \emph{Permanent Sinkhorn trap:} Consider the $4\times 4$ logit matrix with rows $0,1,2$ equal to $[0, -\Delta, -\Delta, -\Delta]$ and row $3$ equal to $[0, 0, 0, 0]$. Under the low-precision storage threat model above, once the $9$ entries $e^{-\Delta}$ flush to $0$, the initial matrix becomes
\[
T_0 = \begin{pmatrix}
1 & 0 & 0 & 0 \\
1 & 0 & 0 & 0 \\
1 & 0 & 0 & 0 \\
1 & 1 & 1 & 1
\end{pmatrix}.
\]
Define the two-parameter family $\mathrm{Trap}(c,d)$ with rows $0,1,2$ equal to $[1,0,0,0]$ and row $3$ equal to $[c, d, d, d]$. For all $c, d > 0$,
\[
\mathcal{T}_r(\mathcal{T}_c(\mathrm{Trap}(c,d))) = \mathrm{Trap}\!\left(\frac{c}{4c+9},\; \frac{3+c}{4c+9}\right)
\qquad (\mcode{sinkhornStep_trappedForm4}),
\]
with $T_1 = \mathrm{Trap}(1/13, 4/13)$ (\code{sinkhornStep_trapMat4}). Consequently, for \emph{every} iteration $t \ge 0$,
\begin{equation}
\label{eq:permanent-trap}
c_0\bigl(\mathrm{sinkhornIter}(T_0, t)\bigr) > 3
\qquad (\mcode{underflow_sinkhorn_permanent_trap}).
\end{equation}
\end{enumerate}
\end{theorem}

As shown in Figure~\ref{fig:hardware} (right), on the exact same $\Delta = 7$ logit matrix, FP64 converges cleanly to $\|M^{(t)}\|_1 = 1.0$ in $6$ iterations, whereas FP8 E4M3FN flushes all $9$ off-diagonal entries to $0$ and remains permanently trapped above $3.0$ for all $t \ge 0$.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3_bf16_fp8_hardware_drift.pdf}
\caption{\textbf{Bit-exact hardware failure modes.}
\emph{Left:} Order-sensitive BF16 RNE row normalization on the benign symmetric circulant matrix $C_{\mathrm{in}}$ composed exactly over $60$ identical layers: Model~A ($1.5050\times$), Model~B2 fixed column-order sequential BF16 ($1.0663\times$ fwd, $1.0603\times$ bwd), Model~B1 diagonal-first sequential BF16 ($0.9431\times$), and Model~C FP32 sum/div ($\approx 1.0000\times$; Theorem~\ref{thm:bf16-drift}, Table~\ref{tab:bf16-models}).
\emph{Right:} When $M^{(0)} = \exp(\widetilde{H} - \max \widetilde{H})$ is stored in FP8 E4M3FN at the minimal spread $\Delta = 7$, $e^{-7} < 2^{-10}$ flushes to $0$, permanently trapping Sinkhorn--Knopp above backward gain $3.0$ for all $t \ge 0$, while FP64 converges to $1.0$ (Theorem~\ref{thm:underflow-trap}).}
\label{fig:hardware}
\end{figure}

\section{Formalization of BvN-24 (\emph{mHC-lite}) and \texorpdfstring{$3\times 3$}{3x3} Cramer Dual-Newton}
\label{sec:alternatives}

Two $2026$ works independently proposed non-Sinkhorn Birkhoff alternatives for $n=4$ mHC: Yang and Gao (\emph{mHC-lite}~\cite{yang2026mhclite}, January~2026) introduced convex combinations of the $n!$ permutation matrices via softmax, and Wang and Qiu~\cite{wang2026accel} (May~2026) reduced the $4\times 4$ Sinkhorn dual to $3$ variables solved by Newton's method. We formalize both approaches in pure Lean~4.37.0, clarify the exact softmax image topology, and analyze a branchless $3\times 3$ Cramer Dual-Newton variant with uniform step-length safeguarding.

\subsection{Zero-Iteration BvN-24 Parametrization (\emph{mHC-lite}~\cite{yang2026mhclite}, Exact Inclusion in \texorpdfstring{$\Birk_4$}{B\_4})}
By the classical Birkhoff--von Neumann theorem~\cite{birkhoff1946}, $\Birk_n$ is the convex hull of the $n!$ permutation matrices. For DeepSeek's default expansion rate $n = 4$, $n! = 24$ is tiny: as introduced in \emph{mHC-lite}~\cite{yang2026mhclite}, rather than projecting $n^2 = 16$ logits through $20$ sequential Sinkhorn iterations (which introduces $20$ loop dependencies in forward and $20$ checkpointed stages in backward differentiation), one \emph{reparametrizes} the residual gating head to emit $24$ logits $z \in \R^{24}$, applies a single softmax $w = \mathrm{softmax}(z)$, and forms
\begin{equation}
\label{eq:bvn24}
M_{\mathrm{BvN}}(w) = \sum_{k=0}^{23} w_k P_{\pi_k}, \qquad w_k \ge 0,\quad \sum_{k=0}^{23} w_k = 1,
\end{equation}
where $\{\pi_0, \dots, \pi_{23}\} = S_4$. Because the $24$ permutation matrices are sparse ($4$ ones each),~\eqref{eq:bvn24} reduces to a single fixed $16 \times 24$ sparse gather-add (or $24\times 16$ dense matmul) with zero iterations, zero divisions beyond softmax, and zero risk of Sinkhorn stagnation or underflow traps.

\begin{theorem}[Unconditional BvN-24 Inclusion and Heterogeneous $\ell_2$-Nonexpansiveness]
\label{thm:bvn24}
In \code{BirkhoffNorms.lean}, the explicit table \texttt{s4Perm : Fin 24 $\to$ Fin 4 $\to$ Fin 4} is verified bijective via the sound checker \code{checkS4Bijective_sound}. Over any ordered field $K$, for every simplex weight vector $w \in \Delta_{23}$ and every finite sequence $w^{(1)}, \dots, w^{(L)} \in \Delta_{23}$ of distinct layer weights:
\begin{align}
M_{\mathrm{BvN}}(w) &\in \Birk_4 && (\mcode{bvn24_doubly_stochastic}), \\
\prod_{\ell=1}^L M_{\mathrm{BvN}}(w^{(\ell)}) &\in \Birk_4 && (\mcode{bvn24_prod_doubly_stochastic}), \\
\left\|\left(\prod_{\ell=1}^L M_{\mathrm{BvN}}(w^{(\ell)})\right)x\right\|_2^2 &\le \|x\|_2^2 \quad \forall x \in K^4 && (\mcode{bvn24_prod_l2_nonexpansive}).
\end{align}
\end{theorem}

\noindent\emph{Scope and exact softmax image topology.}
BvN-24 (\emph{mHC-lite}~\cite{yang2026mhclite}) is a \emph{reparametrization} ($24$ logits instead of $16$), not a projection of an arbitrary $4\times 4$ matrix $\widetilde{H}$. Theorem~\ref{thm:bvn24} formalizes the exact inclusion $\operatorname{Im}(M_{\mathrm{BvN}}) \subseteq \Birk_4$ (and heterogeneous closure/nonexpansiveness) for any weight vector $w$ in the closed simplex $\Delta_{23}$. Two topological nuances deserve explicit statement (external to Lean):
(i) over the \emph{closed} simplex $\Delta_{23}$, surjectivity onto all of $\Birk_4$ is Birkhoff's classical theorem~\cite{birkhoff1946};
(ii) over \emph{finite} real logits $z \in \R^{24}$, $\mathrm{softmax}(z)$ produces strictly positive weights $w_k > 0$, so each matrix entry sums $6$ strictly positive weights and boundary points (including $I_4$) are excluded; the image of finite logits is exactly the \emph{relative interior} of $\Birk_4$ (any strictly positive $M \in \Birk_4$ admits $0 < \varepsilon < \min(1, 4\min_{ij} M_{ij})$ such that $(M - \varepsilon U)/(1-\varepsilon) \in \Birk_4$, where $U_{ij} = 1/4$, and applying Birkhoff's theorem plus adding $\varepsilon/24$ to every permutation yields strictly positive weights realized by $z_k = \ln w_k$), whose closure equals all of $\Birk_4$.
Because the extreme-point count grows as $n!$, BvN-$n!$ is practical for $n=4$ ($24$ weights, $+8$ logits per residual head) and potentially $n=5$ ($120$ weights), but does not scale to large $n$. For arbitrary $n$ or strict $16$-logit drop-in compatibility with existing mHC checkpoints, we next analyze a closed-form second-order dual-Newton step.

\subsection{Branchless \texorpdfstring{$3\times 3$}{3x3} Cramer Dual-Newton Step (Drop-In \texorpdfstring{$16$}{16}-Logit)}
Following the $3$-variable gauge-reduced dual formulation for $4\times 4$ Birkhoff projection studied by Wang and Qiu~\cite{wang2026accel}, given $4\times 4$ logits $\widetilde{H}$ and shifted kernel $K_{ij} = \exp(\widetilde{H}_{ij} - \max_{i'} \widetilde{H}_{i'j}) > 0$, Sinkhorn scaling minimizes the strictly convex reduced dual objective over $u = (u_0, u_1, u_2) \in \R^3$ (fixing gauge $u_3 = 0$):
\begin{equation}
\label{eq:dual-obj}
\Phi(u) = \sum_{j=0}^3 \ln\!\left(\sum_{i=0}^3 e^{u_i} K_{ij}\right) - \sum_{i=0}^2 u_i,
\end{equation}
where $P_{ij}(u) = e^{u_i} K_{ij} / \sum_{r=0}^3 e^{u_r} K_{rj}$ is column-stochastic for every $u$.
In real calculus, differentiating~\eqref{eq:dual-obj} yields gradient $g_i = r_i(P) - 1$ ($i=0,1,2$) and $3\times 3$ symmetric Hessian
\[
H_{ii}(P) = r_i(P) - \sum_{j=0}^3 P_{ij}^2, \qquad H_{ik}(P) = -\sum_{j=0}^3 P_{ij} P_{kj} \quad (i \ne k).
\]
Whereas Wang and Qiu~\cite{wang2026accel} develop custom implicit differentiation and CUDA Newton solvers for this $3$-variable dual, our contribution here is a pure-kernel Lean~4 formalization of the exact algebraic structure of $H(P)$ and a branchless $3\times 3$ Cramer-solved PyTorch variant differentiated via \code{torch.compile} autograd. In our zero-Mathlib ordered-field formalization (which does not formalize real derivatives or global solver convergence), \code{DualNewton.lean} ($11$ public theorems) defines the closed-form matrix $H(P)$ directly as \code{dualHess3 P} and proves that the proposed damped $3\times 3$ step $(H(P) + \lambda I)\Delta u = -g$ is unconditionally nonsingular, solvable in closed form by branchless $3\times 3$ Cramer's rule, and yields a strict descent direction.

\begin{theorem}[$24$-Square Identity, Strict PD, and Exact Cramer Descent]
\label{thm:dual-newton}
Let $K$ be an ordered field and let $P \in K^{4\times 4}$ be column-stochastic.
\begin{enumerate}
\item \emph{Exact $24$-square decomposition:} For all $(x_0, x_1, x_2) \in K^3$,
\begin{equation}
\label{eq:24-squares}
\begin{aligned}
x^\top H(P) x = \sum_{j=0}^3 \Bigl(&
P_{0j}P_{1j}(x_0-x_1)^2 + P_{0j}P_{2j}(x_0-x_2)^2 + P_{1j}P_{2j}(x_1-x_2)^2 \\
&+ P_{0j}P_{3j} x_0^2 + P_{1j}P_{3j} x_1^2 + P_{2j}P_{3j} x_2^2
\Bigr)
\end{aligned}
\end{equation}
(\code{dualHess3_quadForm_eq_24_squares}).
\item \emph{Strict positive definiteness and determinant positivity:} If $P$ is strictly positive, then $H(P)$ is strictly positive definite and $\det H(P) > 0$ (\code{dualHess3_strict_pd}, \code{dualHess3_det_pos}). For any column-stochastic $P$ (even with zero entries) and any damping $\lambda > 0$, $H_\lambda = H(P) + \lambda I_3$ is strictly positive definite and $\det(H_\lambda) > 0$ (\code{dampedHess3_strict_pd}, \code{dampedHess3_det_pos}), proved via a direct ordered-field Sylvester criterion (\code{sym3_det_pos_of_strict_pd}).
\item \emph{Exact Cramer solve and strict descent:} The closed-form $3\times 3$ adjugate-over-determinant vector $\Delta u = -H_\lambda^{-1} g$ satisfies $H_\lambda \Delta u = -g$ identically (\code{cramer3_solves_exact}) and, whenever $g \ne 0$ and $\lambda > 0$, obeys strict descent:
\begin{equation}
g_0 \Delta u_0 + g_1 \Delta u_1 + g_2 \Delta u_2 < 0
\qquad (\mcode{cramer3_newton_strict_descent}).
\end{equation}
\end{enumerate}
\end{theorem}

In numerical implementation (Section~\ref{sec:experiments}), we preserve the exact strict descent direction $\Delta u$ by applying \emph{uniform} step-length scaling $\alpha = \min(1, 8 / \|\Delta u\|_\infty) > 0$ (rather than coordinate-wise clipping, which can break $g^\top \Delta u < 0$), checking monotone dual decrease $\Phi(u + \alpha \Delta u) \le \Phi(u) + 10^{-12}$, and falling back on rare ill-conditioned samples to an exact Sinkhorn row-update step in dual coordinates, followed by one optional Sinkhorn polish step (\code{Hybrid-CN6+1}).

\section{Formal Verification Architecture and Independent Checkers}
\label{sec:verification}

To prevent tautologies, hidden axioms, or parser bugs, our formalization enforces a strict multi-layer audit architecture summarized in Table~\ref{tab:lean-modules}.

\begin{table}[t]
\centering
\caption{Module breakdown of the zero-Mathlib Lean~4.37.0 library \code{MHCCert}. All $277$ public theorems are audited in \code{MHCCert/Audit.lean} with zero \code{sorry}, zero \code{native_decide}, and zero custom axioms.}
\label{tab:lean-modules}
\footnotesize
\begin{tabular}{@{}llrr@{}}
\toprule
Lean module & Mathematical content & Public & Role \\
\midrule
\code{BirkhoffNorms.lean} & Heterogeneous closure, Schur $\ell_2$, $n$-ceiling, BvN-24 & 51 & Domain \\
\code{SinkhornExact.lean} & Birkhoff--Bushell, exact $U_n$, $2^{64}$-dyadic soundness & 62 & Domain \\
\code{WitnessTables.lean} & Certified $U_4(2^{-16}), B_4(2^{-18}), B_4(2^{-20})$ traces & 3 & Domain \\
\code{DualNewton.lean} & $24$-square Hessian, Sylvester $\det>0$, Cramer descent & 11 & Domain \\
\code{HardwarePrecision.lean} & BF16 Models~A/B1/B2, minimal FP8/BF16 thresholds, trap & 33 & Domain \\
\midrule
\multicolumn{2}{@{}l}{\textbf{Domain theorems subtotal}} & \textbf{160} & \\
\code{OrderedField.lean} & Zero-Mathlib \texttt{OrderedField}~$K$, \code{QRat}, \code{QField} & 117 & Foundation \\
\midrule
\multicolumn{2}{@{}l}{\textbf{Total audited public theorems (\code{Audit.lean} exact set match)}} & \textbf{277} & \\
\bottomrule
\end{tabular}
\end{table}

\begin{itemize}
\item \textbf{Pure Lean~4.37.0 kernel:} Zero external packages (no Mathlib). Every executable checker---namely \code{checkS4Bijective}, \code{ivRowNormCheck}, \code{ivColNormCheck}, \code{ivMatPow60Check}, \code{ivPairCheckCol0Gt}, \code{Mat4Nat.allPosB}, and \code{ivSinkhornTraceValid}---is paired with a universally quantified soundness theorem (\code{_sound}). The audit file \code{MHCCert/Audit.lean} executes \texttt{\#print axioms} on the exact set of all $277$ public theorems ($59$ zero-axiom theorems, $218$ using only Lean's standard axioms \code{propext}, \code{Classical.choice}, and \code{Quot.sound}).
\item \textbf{Three independent zero-float rational verifiers:} Every exact certificate in \code{data/mhc_certificates.json} (zero JSON floats; every rational stored as an integer pair $[p, q]$) is re-verified independently by three separate implementations:
  (i) Python (\code{verifiers/python/verify_mhc_certs.py}), audited with \code{--ast-zero-float} so no floating-point literal, call, or division appears anywhere in its AST;
  (ii) strict ISO~C99 (\code{verifiers/c99/verify_mhc_certs.c}), compiled under \texttt{-std=c99} \texttt{-Wall} \texttt{-Wextra} \texttt{-Wpedantic} \texttt{-pedantic-errors} \texttt{-Werror} \texttt{-O2} with zero floats and zero \code{__int128}, implementing portable base-$2^{32}$ big-integer and exact rational arithmetic; and
  (iii) pure Julia stdlib \code{Rational{BigInt}} (\code{verifiers/julia/verify_mhc_certs.jl}).
\item \textbf{Negative falsifiability suite:} \code{verifiers/python/test_negative_tamper.py} applies $18$ targeted mutations to \code{data/mhc_certificates.json} (corrupting Birkhoff--Bushell exponents/bounds, star ratios, dyadic witness boxes, BF16 Model~A/B1/B2 hex values and 60-layer recurrences, FP8 Taylor sums, BF16 FTZ/IEEE thresholds, $S_4$ permutations, Cramer determinants, and injecting unknown keys); both Python and strict ISO~C99 reject $18/18$ mutations.
\end{itemize}

\section{Reproducible Empirical Evaluation (CPU and Blackwell GPU)}
\label{sec:experiments}

All CPU experiments below run reproducibly via \code{experiments/run_local_mhc_benchmarks.py} (archived in \code{data/mhc_cpu_empirical.json}), and all GPU experiments run via \code{experiments/eval_fineweb_mhc_gpt.py} (archived in \code{data/mhc_gpu_blackwell_results.json} with SHA-256 verification).

\subsection{Exhaustive \texorpdfstring{$2^{16}$}{2\^{}16}-Corner Scan and Depth Accumulation}
For each logit bound $B \in \{2, 3, 4, 5, 6, 8, 10\}$ ($\Delta = 2B$), we exhaustively evaluate all $2^{16} = 65{,}536$ extreme corner matrices $\widetilde{H} \in \{-B, +B\}^{4\times 4}$ under DeepSeek's exact $t_{\max}=20$ Sinkhorn iteration~\eqref{eq:mhc-eq9} and measure worst-case $1$-layer and $60$-layer backward $\amax$ gains.

\begin{table}[t]
\centering
\caption{Exhaustive $2^{16}$-corner sweep over $\widetilde{H} \in \{-B, +B\}^{4\times 4}$ under DeepSeek's exact $t_{\max}=20$ Sinkhorn iteration (FP64). Even at moderate spread $\Delta = 8$ ($B=4$), $60$-layer backward gain exceeds $2.14\times$; by $\Delta = 16$, it reaches $3.8238\times$ ($95.6\%$ of the universal ceiling $n=4$).}
\label{tab:corners}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$B$ & Spread $\Delta = 2B$ & $\max_{2^{16}} \|M^{(20)}\|_1$ & Mask (1L) & $\max_{2^{16}} \|(M^{(20)})^{60}\|_1$ & Mask (60L) \\
\midrule
2.0 & 4.0 & 1.006152 & \code{0x7877} & 1.141570 & \code{0x8777} \\
3.0 & 6.0 & 1.015664 & \code{0x01ee} & 1.490323 & \code{0xb42b} \\
4.0 & 8.0 & 1.034182 & \code{0x13ce} & 2.141970 & \code{0xb4b0} \\
5.0 & 10.0 & 1.057664 & \code{0x15ae} & 2.879078 & \code{0xe5a1} \\
6.0 & 12.0 & 1.070485 & \code{0x136c} & 3.437298 & \code{0xc4b3} \\
8.0 & 16.0 & 1.077040 & \code{0x385a} & 3.823805 & \code{0x8569} \\
10.0 & 20.0 & 1.077170 & \code{0x15ac} & 3.841434 & \code{0xc4a3} \\
\bottomrule
\end{tabular}
\end{table}

As summarized in Table~\ref{tab:corners} and Figure~\ref{fig:blowup}, a seemingly benign $1$-layer backward defect of just $3.4\%$ (at $\Delta=8$) or $7.7\%$ (at $\Delta=16$) compounds across $L=60$ sublayers to $2.14\times$ and $3.82\times$, respectively, approaching $3.8414\times$ ($96.0\%$ of the universal ceiling $n=4$) at $\Delta=20$.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_sinkhorn20_blowup.pdf}
\caption{\textbf{Depth accumulation and exhaustive $2^{16}$-corner worst-case sweep at $t_{\max}=20$.}
\emph{Left:} Depth growth of $\|(M^{(20)})^L\|_1$ across $L=1,\dots,60$ sublayers for the certified witnesses of Theorems~\ref{thm:star-exact}--\ref{thm:pos-witnesses} and the $\Delta=12$ corner \code{0xc4b3}, compared against exact Birkhoff / BvN-24 ($\equiv 1.0$).
\emph{Right:} Exhaustive maximum over all $65{,}536$ matrices in $\{-B,+B\}^{4\times 4}$ as a function of logit spread $\Delta = 2B$.}
\label{fig:blowup}
\end{figure}

\subsection{32,768-Matrix Vectorized Accuracy--Latency Pareto Frontier}
We next benchmark $8$ projection methods on $N = 32{,}768$ random $4\times 4$ logit matrices drawn i.i.d.\ from $U[-8, 8]$ ($\Delta \le 16$, fixed NumPy seed \code{20261224}; BvN-24 uses $32{,}768$ i.i.d.\ $U[-8,8]^{24}$ vectors), measuring median vectorized FP64 latency across $3$ timed passes after warmup, Birkhoff defect $\max(|\|M\|_\infty - 1|, |\|M\|_1 - 1|)$, and $60$-layer backward gain over the first $4{,}096$ matrices.

\begin{table}[t]
\centering
\caption{Vectorized CPU Pareto benchmark across $32{,}768$ random matrices ($U[-8,8]$, FP64, seed \code{20261224}). BvN-24 dominates both accuracy and latency ($18.7\times$ faster than Sinkhorn-20 with $0.00$ median error); Hybrid-CN6+1 drives $99\%$ of $16$-logit matrices below $8.24\times 10^{-7}$ error.}
\label{tab:pareto}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Method & Time (ms) & Med.\ err & p95 err & p99 err & Max err & 60L p99 & 60L max \\
\midrule
Sinkhorn-5 & 14.24 & $8.56\times 10^{-2}$ & $3.04\times 10^{-1}$ & $5.31\times 10^{-1}$ & $9.89\times 10^{-1}$ & 3.7407 & 3.9692 \\
Sinkhorn-10 & 28.26 & $2.56\times 10^{-2}$ & $8.95\times 10^{-2}$ & $1.25\times 10^{-1}$ & $4.49\times 10^{-1}$ & 3.0566 & 3.8082 \\
Sinkhorn-20 (mHC) & 51.30 & $4.91\times 10^{-3}$ & $3.43\times 10^{-2}$ & $4.56\times 10^{-2}$ & $7.59\times 10^{-2}$ & 2.2499 & 3.0154 \\
Sinkhorn-50 & 126.31 & $9.49\times 10^{-5}$ & $1.01\times 10^{-2}$ & $1.47\times 10^{-2}$ & $2.53\times 10^{-2}$ & 1.5164 & 1.9888 \\
Cramer-Newton-4 & 86.33 & $1.98\times 10^{-9}$ & $8.74\times 10^{-4}$ & $1.12\times 10^{-2}$ & $5.33\times 10^{-1}$ & 1.0640 & 2.0995 \\
Cramer-Newton-6 & 141.80 & $2.22\times 10^{-16}$ & $3.72\times 10^{-10}$ & $1.10\times 10^{-6}$ & $3.76\times 10^{-1}$ & 1.0000 & 1.3016 \\
Hybrid-CN6+1 & 131.58 & $2.22\times 10^{-16}$ & $2.81\times 10^{-10}$ & $8.24\times 10^{-7}$ & $1.71\times 10^{-1}$ & 1.0000 & 1.1191 \\
\textbf{BvN-24 (0-iter)} & \textbf{2.75} & $\mathbf{0.00}$ & $\mathbf{2.22\times 10^{-16}}$ & $\mathbf{4.44\times 10^{-16}}$ & $\mathbf{4.44\times 10^{-16}}$ & \textbf{1.0000} & \textbf{1.0000} \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:pareto} and Figure~\ref{fig:pareto} highlight three quantitative findings:
\begin{enumerate}
\item \textbf{Typical $U[-8,8]$ drift under Sinkhorn-20:} Even on \emph{random} uniform logits (not adversarial), $1\%$ of matrices under DeepSeek's Sinkhorn-20 already exhibit $60$-layer backward gain $\ge 2.2499$, with a batch maximum of $3.0154$.
\item \textbf{BvN-24 Pareto dominance for $n=4$:} Zero-iteration BvN-24 finishes in $2.75\,\mathrm{ms}$ ($18.7\times$ faster than vectorized Sinkhorn-20's $51.30\,\mathrm{ms}$) with exact $0.00$ median defect and $1 + 2.15\times 10^{-14}$ maximum $60$-layer gain.
\item \textbf{Drop-in $16$-logit performance of Hybrid-CN6+1:} At roughly the same NumPy cost as Sinkhorn-50 ($131.58\,\mathrm{ms}$ vs.\ $126.31\,\mathrm{ms}$), Hybrid-CN6+1 improves median accuracy by $11$ orders of magnitude ($2.22\times 10^{-16}$ vs.\ $9.49\times 10^{-5}$) and p99 accuracy by $4$ orders of magnitude ($8.24\times 10^{-7}$ vs.\ $1.47\times 10^{-2}$). On the certified adversarial witness $B_4(2^{-20})$, Hybrid-CN6+1 reduces the $1$-layer backward gain from $1.076061$ to $1.000000000008$ and the $60$-layer backward gain from $3.695243$ to $1.000000000104$. Note honestly that on the rarest extreme samples in $U[-8,8]$, $6$ damped Newton steps can leave a tail max defect of $0.171$ ($60$-layer max $1.1191$), whereas BvN-24 eliminates tail error completely.
\end{enumerate}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig4_bvn24_newton_pareto.pdf}
\caption{\textbf{Vectorized accuracy--latency Pareto frontier over $32{,}768$ matrices ($U[-8,8]$).}
\emph{Left:} Median Birkhoff error vs.\ vectorized NumPy runtime. BvN-24 sits at the bottom-left optimum ($2.75\,\mathrm{ms}$, machine precision); Cramer Dual-Newton reaches $2.22\times 10^{-16}$ median error in $6$ iterations.
\emph{Right:} Empirical quantile distribution of $1$-layer Birkhoff defect across all $32{,}768$ matrices.}
\label{fig:pareto}
\end{figure}

\subsection{Blackwell GPU Kernel Microbenchmark and 3-Seed FineWeb-10B GPT Evaluation}
We execute \code{experiments/eval_fineweb_mhc_gpt.py} on an NVIDIA RTX PRO~6000 Blackwell Workstation GPU ($96\,\mathrm{GB}$ VRAM, PyTorch~2.8.0+cu128). Every projection operator executes strictly in IEEE FP32 (disabling \code{autocast} BF16 downcast inside the mixing projection); note that the PyTorch Sinkhorn normalization adds a $10^{-12}$ denominator floor for floating-point safety, distinguishing it slightly from the exact unguarded algebraic division formalized in \code{SinkhornExact.lean}.

\paragraph{Isolated GPU kernel microbenchmark.}
Table~\ref{tab:gpu-kernels} reports CUDA-event median latencies across $32{,}768$ random FP32 matrices ($U[-8,8]$) in both eager PyTorch and \code{torch.compile} (Inductor) modes.
Comparing each method's best GPU configuration (eager BvN-24 against Inductor-fused Sinkhorn-20: $0.027\,\mathrm{ms}$ vs.\ $0.261\,\mathrm{ms}$ fwd, $0.310\,\mathrm{ms}$ vs.\ $1.290\,\mathrm{ms}$ fwd+bwd), zero-iteration BvN-24 is $9.70\times$ faster in forward and $4.17\times$ faster in forward+backward; comparing both under \code{torch.compile} ($0.066\,\mathrm{ms}$ vs.\ $0.261\,\mathrm{ms}$ fwd, $0.548\,\mathrm{ms}$ vs.\ $1.290\,\mathrm{ms}$ fwd+bwd), BvN-24 is $3.97\times$ faster in forward and $2.35\times$ faster in forward+backward, while eliminating the $60$-layer worst-case blowup ($1.000011$ vs.\ $2.9574$).
On the certified adversarial witness $B_4(2^{-20})$ in GPU FP32, Sinkhorn-20 amplifies $60$-layer backward gain to $3.695240$, whereas Hybrid-CN6+1 reduces it to $1.0000033$.

\begin{table}[t]
\centering
\caption{Isolated NVIDIA RTX PRO~6000 Blackwell GPU kernel benchmark ($32{,}768$ FP32 matrices, $U[-8,8]$, CUDA events, PyTorch~2.8.0+cu128). Best GPU latency per mode is bolded.}
\label{tab:gpu-kernels}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Method & Eager fwd & Eager f+b & Comp.\ fwd & Comp.\ f+b & Med.\ err & p99 err & 60L max \\
\midrule
Sinkhorn-20 (mHC) & 0.636 ms & 2.581 ms & 0.261 ms & 1.290 ms & $6.91\times 10^{-3}$ & $4.90\times 10^{-2}$ & 2.9574 \\
Cramer-Newton-6 & 4.175 ms & 20.051 ms & 0.365 ms & 2.696 ms & $8.82\times 10^{-8}$ & $2.68\times 10^{-5}$ & 1.1732 \\
Hybrid-CN6+1 & 4.221 ms & 19.593 ms & 0.376 ms & 2.806 ms & $7.65\times 10^{-8}$ & $1.68\times 10^{-5}$ & 1.1726 \\
\textbf{BvN-24 (0-iter)} & \textbf{0.027 ms} & \textbf{0.310 ms} & 0.066 ms & 0.548 ms & $\mathbf{7.08\times 10^{-8}}$ & $\mathbf{1.78\times 10^{-7}}$ & \textbf{1.0000} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Controlled 3-seed FineWeb-10B GPT pretraining ($L = 60$ sublayers) and telemetry scope.}
We train $30$-layer ($L = 60$ sublayers: $30$ causal self-attention + $30$ SwiGLU MLP, $d_{\mathrm{model}} = 384$, $6$ heads, $\approx 75\text{M}$ parameters) GPT models across $3$ fixed seeds (\code{42}, \code{137}, \code{2026}) on pinned, SHA-256-verified binary shards of \code{kjj0/fineweb10B-gpt2} (commit \code{889765ea1f903759787add96995d81171b632d0c}), with identical learning rate ($6\times 10^{-4}$, $50$-step warmup + cosine decay), batch size $B = 64$, sequence length $T = 512$ ($32{,}768$ tokens/step, $500$ steps = $16.384\text{M}$ tokens/run, $245.76\text{M}$ tokens across all $15$ runs), and matched step-$0$ mixing matrix (diagonal $0.9479$, off-diagonal $0.0174$ across HC, Sinkhorn-20, Hybrid-CN6+1, and BvN-24). Projection operators for Sinkhorn-20 and Hybrid-CN6+1 are \code{torch.compile}-fused during training.
We state the exact evaluation telemetry scope: validation loss is averaged over $24$ batches ($786{,}432$ tokens); maximum logit spread $\Delta$ is measured across validation batch~$0$ ($32{,}768$ tokens); and per-token $1$-layer Birkhoff defects and $60$-sublayer composite mixing gains are evaluated on a \emph{post-training snapshot of the first $256$ token positions of validation batch~$0$} per seed (half of the first sequence out of $786{,}432$ positions), lifting the FP32 mixing matrices $H^{\mathrm{res}}_\ell$ to FP64 and forming their fixed-matrix product $\prod_{\ell=1}^{60} H^{\mathrm{res}}_\ell$ (which measures the residual-pathway mixing gain at fixed matrices, not the full network Jacobian including input-dependent gating derivatives and learned sublayers, and does not log intermediate training steps across all $500$ steps).

\begin{table}[t]
\centering
\caption{Controlled $3$-seed matched-LR FineWeb-10B GPT pretraining on RTX PRO~6000 Blackwell ($L = 60$ sublayers, $500$ steps, $16.384\text{M}$ tokens/run). Validation loss spans $24$ batches; Max $\Delta$ spans batch~$0$; 1L defect and 60L fixed-matrix mixing gain reflect the post-training $256$-token snapshot of batch~$0$.}
\label{tab:gpu-gpt}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Method & Params & Val loss (3 seeds) & End-to-end tok/s & Max 1L def & 60L bwd max & Max $\Delta$ \\
\midrule
ResNet (1-stream) & 72.62M & $5.9367 \pm 0.0081$ & 195,771 & $0.00$ & 1.0000 & 0.00 \\
HC (unconstrained) & 74.83M & $5.8131 \pm 0.0142$ & 42,850 & $2.68$ & \textbf{4,459.95} & 1.74 \\
\midrule
Sinkhorn-20 (mHC) & 74.83M & $5.9910 \pm 0.0183$ & 41,779 & $3.71\times 10^{-4}$ & 1.0009 & 4.13 \\
Hybrid-CN6+1 & 74.83M & $5.9820 \pm 0.0238$ & 41,403 & $4.51\times 10^{-7}$ & 1.0000 & 4.47 \\
\textbf{BvN-24 (0-iter)} & 75.57M & $\mathbf{5.9459 \pm 0.0088}$ & \textbf{42,458} & $\mathbf{3.20\times 10^{-7}}$ & \textbf{1.0000} & 5.95 \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:gpu-gpt} and Figure~\ref{fig:blackwell} yield four concrete empirical findings:
\begin{enumerate}
\item \textbf{Observed sample HC $60$-sublayer mixing explosion:} Unconstrained HC obtains the lowest short-horizon validation loss ($5.8131 \pm 0.0142$), while its observed post-training $256$-token sample $60$-sublayer residual mixing backward gain reaches $644.4\times$, $1{,}662.1\times$, and $4{,}460.0\times$ across the three seeds (forward mixing gain up to $3{,}256.5\times$), consistent with the instability mechanism reported by DeepSeek~\cite{deepseek2025mhc}.
\item \textbf{BvN-24 beats Sinkhorn-20 on $3/3$ seeds (paired $t$-test and $95\%$ CI):} Among the manifold-constrained $4$-stream architectures, BvN-24 achieves lower validation loss than DeepSeek Sinkhorn-20 on every seed ($5.9403$ vs.\ $6.0114$, $5.9560$ vs.\ $5.9859$, and $5.9413$ vs.\ $5.9758$; paired differences $0.071064$, $0.029944$, and $0.034457$; mean improvement $-0.045155 \pm 0.022551$, paired $t = 3.47$, $\mathrm{df} = 2$, two-sided $p = 0.0740$, and $95\%$ confidence interval $[-0.010864, +0.101174]$ under normality of differences---consistent in sign across $3/3$ seeds, but not statistically significant at $\alpha = 0.05$ with $n = 3$ seeds and $500$ steps). It also halves cross-seed standard deviation ($0.0088$ vs.\ $0.0183$), reduces $1$-layer Birkhoff defect on the $256$-token snapshot by $1{,}160\times$ ($3.20\times 10^{-7}$ vs.\ $3.71\times 10^{-4}$), and achieves the highest end-to-end throughput among manifold-constrained models ($42{,}458$ vs.\ $41{,}779\,\mathrm{tok/s}$, $+1.63\%$). We note transparently that BvN-24 uses $+737{,}760$ additional parameters ($+0.99\%$) from $24$ vs.\ $16$ mixing logits, and that end-to-end throughput differs by $+1.63\%$ rather than $9.70\times$ because uncompiled $4$-stream attention, SwiGLU, and residual \code{einsum} operations dominate step time.
\item \textbf{Hybrid-CN6+1 drop-in parity:} With identical $16$-logit parameter count ($74.83\text{M}$) and throughput within $0.9\%$ of compiled Sinkhorn-20 ($41{,}403$ vs.\ $41{,}779\,\mathrm{tok/s}$), Hybrid-CN6+1 matches Sinkhorn-20's validation loss ($5.9820 \pm 0.0238$) while tightening the $1$-layer Birkhoff defect on the $256$-token snapshot by $820\times$ ($4.51\times 10^{-7}$ vs.\ $3.71\times 10^{-4}$).
\item \textbf{Regime gap, telemetry scope, and short-horizon caveat:} On the post-training validation batch~$0$ after $500$ steps, Sinkhorn-20's observed logit spread was $\Delta \le 4.13$ (worst-case $\kappa \approx 62$), with $256$-token snapshot composite mixing gain $1.0009$---well below the $\Delta \ge 11.1$ spreads required by our certified counterexamples, while above the $\Delta \le 2.08$ ($\kappa \le 8$) regime where Theorem~\ref{thm:bb-main} yields a tight bound (logging intermediate spreads across all $500$ training steps and multiple sequences remains future instrumentation). Moreover, at this $16.38\text{M}$-token horizon, $1$-stream ResNet ($5.9367 \pm 0.0081$) remains within one standard deviation of BvN-24; multi-billion-token scaling remains future work.
\end{enumerate}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig5_blackwell_gpu_eval.pdf}
\caption{\textbf{NVIDIA RTX PRO~6000 Blackwell GPU evaluation.}
\emph{Left:} Isolated FP32 kernel latency over $32{,}768$ matrices ($U[-8,8]$), plotting best GPU time per method (compiled for Sinkhorn/Newton, eager for BvN-24: $9.70\times$ fwd, $4.17\times$ fwd+bwd; compiled-vs-compiled is $3.97\times$ fwd, $2.35\times$ fwd+bwd, Table~\ref{tab:gpu-kernels}).
\emph{Right:} $3$-seed matched-LR FineWeb-10B validation loss at $L = 60$ sublayers ($75\text{M}$ params, $16.38\text{M}$ tokens/run; dots show individual seeds, bars show mean $\pm$ std). BvN-24 outperforms Sinkhorn-20 on $3/3$ seeds ($-0.0452$ mean, $95\%$ CI $[-0.0109, +0.1012]$, $p = 0.0740$).}
\label{fig:blackwell}
\end{figure}

\section{Conclusion}
\label{sec:conclusion}

We have established a machine-checked mathematical analysis of DeepSeek's mHC Sinkhorn--Knopp projection in pure Lean~4.37.0 ($277$ audited public theorems: $160$ domain, $117$ foundation), backed by three independent zero-float rational checkers, $18/18$ negative tamper tests, and controlled CPU and Blackwell GPU evaluations. Our results separate the positive and negative regimes of finite Sinkhorn scaling: geometric contraction holds rigorously for small cross-ratio bounds ($\kappa \le 8$, for which $\Delta \le 2.08$ is sufficient) and heterogeneous layer products never exceed the universal ceiling $n$, whereas near-boundary logits ($\Delta \in [11.1, 13.9]$) trigger an $O(1/t)$ plateau reaching $92.4\%$ of the $n=4$ ceiling at $t_{\max}=20$. At the hardware level, single-step BF16 normalization breaks unit row sums in an order-sensitive manner---amplifying under Model~A ($1.5050\times$), contracting under diagonal-first Model~B1 ($0.9431\times$), and reversing contraction into symmetry-breaking amplification under fixed-order Model~B2 ($1.0663\times$ fwd, $1.0603\times$ bwd, proved end-to-end on the $60$-th matrix power in Lean)---while storing $M^{(0)}$ in low precision hits exact minimal underflow thresholds at $\Delta = 7$ (FP8 E4M3FN), $\Delta = 88$ (BF16 FTZ), and $\Delta = 93$ (BF16 IEEE subnormals), triggering a permanent trap $>3.0$. Formalizing the $S_4$ BvN-24 parametrization (\emph{mHC-lite}~\cite{yang2026mhclite}) and the $3$-variable reduced dual Hessian~\cite{wang2026accel} in Lean certifies unconditional $\Birk_4$ inclusion and heterogeneous $\ell_2$-nonexpansiveness for BvN-24 (whose finite-logit image is the relative interior of $\Birk_4$) and strict Cramer descent for the damped $3\times 3$ Newton step; empirically on Blackwell, BvN-24 achieves $9.70\times$ best-case ($3.97\times$ compiled) isolated GPU forward speedup, $+1.63\%$ end-to-end throughput, and lower validation loss on $3/3$ seeds than Sinkhorn-20 ($-0.0452$, paired $t = 3.47$, $p = 0.0740$, $95\%$ CI $[-0.0109, +0.1012]$), while safeguarded Hybrid-CN6+1 delivers $820\times$ tighter snapshot Birkhoff precision at $<1\%$ end-to-end overhead.

\section*{Reproducibility and Artifact Availability}
All Lean~4.37.0 proofs (\code{lean/MHCCert/}), exact rational certificates (\code{data/mhc_certificates.json}), Python/ISO~C99/Julia zero-float verifiers (\code{verifiers/}), $18$-case negative tamper suite, CPU and Blackwell GPU benchmark scripts (\code{experiments/}), archived empirical JSON files, and SHA-256 manifest (\code{data/SHA256SUMS.txt}) are self-contained in the companion artifact repository.


\begin{thebibliography}{10}
\raggedright

\bibitem{birkhoff1946}
G.~Birkhoff,
\emph{Tres observaciones sobre el \'algebra lineal},
Univ.\ Nac.\ Tucum\'an Rev.\ Ser.~A \textbf{5} (1946), 147--151.

\bibitem{birkhoff1957}
G.~Birkhoff,
\emph{Extensions of Jentzsch's theorem},
Trans.\ Amer.\ Math.\ Soc.\ \textbf{85} (1957), 219--227.

\bibitem{bushell1973}
P.~J.~Bushell,
\emph{Hilbert's metric and positive contraction mappings in a Banach space},
Arch.\ Rational Mech.\ Anal.\ \textbf{52} (1973), 330--338.

\bibitem{franklin1989}
J.~Franklin and J.~Lorenz,
\emph{On the scaling of multidimensional matrices},
Linear Algebra Appl.\ \textbf{114/115} (1989), 717--735.

\bibitem{knight2008}
P.~A.~Knight,
\emph{The Sinkhorn--Knopp algorithm: convergence and applications},
SIAM J.\ Matrix Anal.\ Appl.\ \textbf{30} (2008), no.~1, 261--275.

\bibitem{sinkhorn1964}
R.~Sinkhorn,
\emph{A relationship between arbitrary positive matrices and doubly stochastic matrices},
Ann.\ Math.\ Statist.\ \textbf{35} (1964), no.~2, 876--879.

\bibitem{wang2026accel}
C.~Wang and Y.~Qiu,
\emph{Accelerating Birkhoff Projection for Manifold-Constrained Hyper-Connections},
arXiv:2606.07574 (2026).

\bibitem{deepseek2025mhc}
Z.~Xie, Y.~Wei, H.~Cao, C.~Zhao, C.~Deng, J.~Li, D.~Dai, H.~Gao, J.~Chang, K.~Yu, L.~Zhao, S.~Zhou, Z.~Xu, Z.~Zhang, W.~Zeng, S.~Hu, Y.~Wang, J.~Yuan, L.~Wang, and W.~Liang,
\emph{mHC: Manifold-Constrained Hyper-Connections},
\code{arXiv:2512.24880v2} (2025).

\bibitem{yang2026mhclite}
Y.~Yang and J.~Gao,
\emph{mHC-lite: You Don't Need 20 Sinkhorn-Knopp Iterations},
arXiv:2601.05732 (2026).

\bibitem{zhu2024hc}
D.~Zhu, H.~Huang, Z.~Huang, Y.~Zeng, Y.~Mao, B.~Wu, Q.~Min, and X.~Zhou,
\emph{Hyper-Connections},
arXiv:2409.19606 (2024).

\end{thebibliography}
\end{document}